\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Implication and difference for point spectra}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Finite Expressibility of Implication and Difference for Point Spectra},
  pdfkeywords={Rational points, field extensions, relative implication, relative difference, finite expressibility}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{dashedarrowright}{21E2}
  \pdfglyphtounicode{notlessequal}{2270}
  \pdfglyphtounicode{subsetnoteql}{228A}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txmia/M}{1D510}
  \pdfglyphtounicode{tfm:txsy/L}{2112}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\T}{\Omega_k}
\newcommand{\LL}{\mathcal L_k}
\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\dn}{\mathord{\downarrow}}
\newcommand{\Spec}{\operatorname{Spec}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Rr}{\mathcal R}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Alb}{\operatorname{Alb}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\underline{\operatorname{Hom}}}
\newcommand{\dif}{\mathbin{\smallsetminus_{\!{\mathcal L}}}}
\newcommand{\CC}{\mathcal C}
\newcommand{\kk}{\overline{k}}
\newcommand{\ee}{\varnothing}
\newcommand{\hd}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\begin{document}
\title{Finite Expressibility of Implication and Difference\\for Point Spectra}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
The point spectrum of a scheme records which field extensions admit a rational point. For finite-type schemes \(X,Y\) over a field \(k\), consider the fields \(K/k\) over which every extension \(L/K\) with an \(X\)-point also has a \(Y\)-point. In characteristic zero we prove that this class is itself the point spectrum of a finite-type scheme whenever \(\dim Y\le1\), with no restriction on \(\dim X\). This includes singular and open targets. A known surface example makes the bound sharp over \(\Q\). We then ask for the least finite-type spectrum whose union with the spectrum of \(Y\) covers that of \(X\). Over a number field, assuming \(X\) has finitely many points over every finite extension, we characterize existence of this relative difference by finitely many intermediate-field tests after stratification. A genus-two curve and a quadratic field already give a pair with no relative difference.
\end{abstract}



\section{Two questions about rational points}

Let \(k\) be a field. For a finite-type \(k\)-scheme \(X\) write \(P_X(K)=1\) if \(X(K)\ne\ee\) and \(P_X(K)=0\) otherwise. Here \(K\) ranges over \emph{all} field extensions of \(k\). We call \(P_X\) the point spectrum of \(X\). We identify schemes giving the same predicate and order their spectra by implication on all fields. The resulting bounded distributive lattice \(\LL\) has meet given by product and join by disjoint union. We write \(0=P_{\ee}\) and \(1=P_{\Spec k}\). A presentation of \(P\) is any finite-type scheme \(X\) with \(P=P_X\). It is proper if \(X\) is proper over \(k\). The elements of \(\LL\) are precisely the field conditions expressible by a single existential sentence with constants from \(k\). Use a finite affine cover in one direction. For the converse, take disjunctive normal form and replace \(f\ne0\) by \(ft=1\) with a new variable \(t\).

Suppose \(P=P_X\) and \(Q=P_Y\). Two questions arise when one compares \(P\) with \(Q\).
\begin{enumerate}
\item Which extra hypothesis \(D\) is weakest among those making \(P\) imply \(Q\)? We seek the greatest \(D\in\LL\) with \(D\wedge P\le Q\).
\item How little must be added to \(Q\) to cover \(P\)? We seek the least \(D\in\LL\) with \(P\le Q\vee D\). We denote this \emph{relative difference}, when it exists, by \(P\dif Q\).
\end{enumerate}
For the first problem the natural candidate is
\begin{equation}\label{eq:res}
 \Rr(P,Q)(K)=1 \quad\Longleftrightarrow\quad
 \text{for every }L/K,\quad P(L)=1\ \Longrightarrow\ Q(L)=1.
\end{equation}
The quantifier over extensions is essential. For \(X=\Spec\Q(i)\) and \(Y=\ee\), ordinary implication holds at \(\Q\), whereas \eqref{eq:res} fails there. In the opposite direction, the pointwise difference \(1\setminus P_X\) holds at \(\Q\) and fails at \(\Q(i)\). Such a class cannot be a point spectrum, since points persist under extension.

\begin{theorem}[Implication for one-dimensional targets]\label{thm:main}
Let \(k\) have characteristic zero. For every finite-type \(X/k\) and every finite-type \(Y/k\) of dimension at most one, \(\Rr(P_X,P_Y)\) belongs to \(\LL\). It is the greatest solution of the first problem. If \(P_Y\) has a proper presentation, the answer has a smooth projective presentation, possibly disconnected.
\end{theorem}

Two obstacles occur even for a smooth source. A rational map to the completion of an open curve can hit a deleted point along a positive-dimensional subset. Also, when \(Y\) is a disjoint union, the component supplying a point can change with the field. Theorem~\ref{thm:class} handles both issues and allows several higher-dimensional targets. The induction in Section~\ref{sec:reduce} uses a finite list of fixed closed subsets of the source. Section~\ref{sec:ab} constructs this list for punctured abelian torsors by evaluating two maps at the same point.

\begin{theorem}[Difference for curves]\label{thm:curvediff}
Let \(k\) be a number field, let \(C/k\) be a smooth projective geometrically integral curve of genus at least two, and let \(Q\in\LL\). Put \(F=k(C)\).
\begin{enumerate}
\item If \(Q(F)=1\), then \(P_C\dif Q\) exists. It is the join of \(P_{\Spec\kappa(x)}\) over the finitely many closed points \(x\) of \(C\) with \(Q(\kappa(x))=0\).
\item If \(Q(F)=0\), then \(P_C\dif Q\) exists exactly when \(Q(E)=0\) for every finite \(E/k\) minimal for \(C\). In that case it equals \(P_C\).
\end{enumerate}
Here \(E\) is minimal for \(C\) if \(C(E)\ne\ee\) and \(C(M)=\ee\) for every \(k\subseteq M\subsetneq E\).
\end{theorem}

When \(C(k)=\ee\), minimal fields can have unbounded degree. Theorem~\ref{thm:criterion} replaces the test in part \textup{(ii)} by finitely many questions over subfields of constant fields of strata of the target. It also treats higher-dimensional sources with finitely many points over each finite extension. Finding the strata can itself require function-field point tests. We make no claim of decidability.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lcl@{}}
\toprule
Operation & First failure over \(\Q\) & Reason for the lower bound \\
\midrule
Relative implication & \((1,2)\) & Lemma~\ref{lem:source} and Theorem~\ref{thm:main} \\
Relative difference & \((1,0)\) & Zero-dimensional formula \eqref{eq:zero} \\
\bottomrule
\end{tabular}
\caption{Minimum dimensions of source and target, in that order. Both minima in each row occur together. See Corollary~\ref{cor:sharp} and Example~\ref{ex:curves}.}
\label{tab:two}
\end{table}

\subsection*{Relation to earlier results}
Point spectra are examples of detection functors \cite[\S4]{Merkurjev}. Anscombe and Fehm \cite[Proposition~5.1]{AF} prove that inclusion of existential theories passes to function fields of a fixed geometrically integral variety. Here the question is whether one sentence over the base field can express a specified test, uniformly in the extension \(K\).

Over \(\Q\), Li \cite[Propositions~2.1--2.2 and Theorems~1.1, 2.3]{Li} studied \eqref{eq:res} for proper targets, characterized finite expressibility for smooth projective geometrically integral curve sources and projective targets by a bound on the degree of one successful map per field, and proved the smooth projective curve-to-curve case. That work also supplies the surface example in Table~\ref{tab:two}. Its proof for curves uses a line-bundle twist for conics and reduction modulo a fixed integer in a homomorphism group for genus one. Sections~\ref{sec:sb} and \ref{sec:ab} develop these arguments for arbitrary source dimension.

Johnson and Ye \cite[Fact~2.11, Lemma~2.12 and \S3]{JY} bound graph degrees of dominant rational maps from smooth projective varieties to curves of genus at least two. Szachniewicz and Ye \cite[\S6]{SY} study detection of nonconstant maps whose images are not contained in a prescribed boundary. Even when a generic map to an open target is available, some source points may still land on that boundary. Our argument controls the exceptional sets and allows a fresh choice among all target components there. Example~\ref{ex:choice} shows why this matters.

Section~\ref{sec:test} gives an arbitrary-characteristic criterion using piecewise rational rules. Sections~\ref{sec:reduce}--\ref{sec:boundary} prove the implication results. The arithmetic proof for difference in Sections~\ref{sec:diff} and \ref{sec:examples} can be read separately.

\section{When a single point test suffices}\label{sec:test}

Over any field, finite expressibility amounts to a bound on the size of a piecewise rational rule.

\subsection{An ordered space of fields}

Form the set \(\T\) of vectors \(e_K=(P(K))_{P\in\LL}\) in \(\{0,1\}^{\LL}\), with the product topology and coordinatewise order. There is only a set of spectra, since finite lists of polynomial equations suffice. Write \([P]=\{e_K:P(K)=1\}\). The following argument specializes Priestley duality \cite{Priestley} and the clopen criterion for subtraction \cite[Proposition~2.3 and Theorem~2.4]{BGKS}.

\begin{prop}\label{prop:top}
The space \(\T\) is compact, and its clopen upper sets are exactly the \([P]\). Put
\[
 B=[P]\setminus[Q],\qquad
 U=\T\setminus\dn B,\qquad V=\up B,
\]
where \(\dn\) and \(\up\) denote downward and upward closure. Then \(U\) represents \(\Rr(P,Q)\). The greatest solution to the implication problem exists exactly when \(U\) is closed, and the least solution to the difference problem exists exactly when \(V\) is open. The solutions then have truth sets \(U\) and \(V\), respectively.
\end{prop}
\begin{proof}
Each point in the closure of \(\T\) gives a finitely satisfiable list of sentences and negations over \(k\), realized by compactness with the diagram of \(k\). Thus \(\T\) is closed in the compact cube. The order is closed, so \(\dn B\) and \(\up B\) are compact by projection. A point \(s\) of an open upper set is separated from each point \(t\) of its complement by some \([D]\) containing \(s\) and missing \(t\). A finite intersection works for the whole complement by compactness. Thus open upper sets are unions of the \([D]\), and a compact such set is a finite union.

If \(e_K\le e_H\), there is an elementary extension \(H'\) of \(H\) into which \(K\) embeds over \(k\). Indeed every finite fragment of the quantifier-free diagram of \(K\) is realizable in \(H\), by existential transfer. Apply compactness with the elementary diagram of \(H\) \cite{Marker}. Since \(e_{H'}=e_H\), this proves that an ordered successor with type in \(B\) exists precisely when an extension of \(K\) violates \eqref{eq:res}.

The open upper set \(U\) is the union of the clopen upper sets disjoint from \(B\), which are exactly the admissible hypotheses. The closed upper set \(V\) is the intersection of the clopen upper sets containing \(B\). Indeed, if \(s\notin V\), separate each point of \(B\) from \(s\) by a coordinate and use a finite union. If a greatest admissible hypothesis exists it must contain the entire union \(U\). Similarly a least cover must equal the intersection \(V\). In either case the converse follows from the characterization of clopen upper sets.
\end{proof}

\subsection{A uniform bound on piecewise rational rules}

Replace \(X,Y\) by finite disjoint unions of affine charts preserving their spectra, and fix affine embeddings. A \emph{rule of size at most \(n\)} over \(K\) partitions the geometric points of each source chart into at most \(n\) pieces, allowing an empty partition for an empty chart. Each piece is given by a Boolean formula in polynomial equalities with at most \(n\) atoms and connectives in total. Specify a target chart and express each target coordinate as a quotient of polynomials in the source coordinates. On that piece all denominators must be nonzero and the target equations must hold. Every polynomial used in the rule has coefficients in \(K\) and degree at most \(n\).

\begin{prop}[Finite certificates]\label{prop:cert}
There are finite-type \(k\)-schemes \(D_n\) whose increasing spectra record existence of a rule of size at most \(n\). Their union is \(\Rr(P_X,P_Y)\). The following conditions are equivalent.
\begin{enumerate}
\item The relative implication admits a finite-type presentation.
\item It is first-order definable over \(k\) by one sentence.
\item The class of fields satisfying it is closed under ultraproducts.
\item A single size bound suffices over all these fields.
\end{enumerate}
\end{prop}
\begin{proof}
For each of finitely many formula patterns, take all coefficients as parameters. The partition, nonvanishing and image requirements are first-order over an algebraic closure. Quantifier elimination for algebraically closed fields of the given characteristic \cite{Marker} yields a constructible condition on the parameters over \(k\). A tuple in \(K\) satisfies the resulting Boolean combination over \(K\) exactly when it does over \(\overline K\). A finite disjoint union of locally closed pieces therefore represents the condition. Taking the union through size \(n\) gives \(D_n\).

Quantifier elimination also preserves these checks in every algebraically closed overfield. Evaluating the rational functions on an \(L\)-point thus gives an \(L\)-point for every \(L/K\), even in positive characteristic. Conversely, suppose \eqref{eq:res} holds at \(K\). For each irreducible component of a reduced source chart over \(K\), test its function field. A target point there supplies fractions in the source coordinates. After clearing denominators, the target equations hold modulo each component ideal. Remove the zero sets of the denominators and pairwise intersections to get disjoint dense opens with valid rules. Repeat on the reduced closed complement. Noetherian induction yields a finite partition, so some size works.

Existential definability gives \textup{(i)}\(\Rightarrow\)\textup{(ii)}. The implication \textup{(ii)}\(\Rightarrow\)\textup{(iii)} follows from \L o\'s's theorem. For \textup{(iii)}\(\Rightarrow\)\textup{(iv)}, suppose no bound works and choose \(K_n\) satisfying \eqref{eq:res} with \(D_n(K_n)=\ee\). A nonprincipal ultraproduct over the positive integers misses each fixed \(D_m\), a contradiction to (iii). Finally a bound in \textup{(iv)} gives \(D_n\) itself as a presentation.
\end{proof}

\begin{remark}
Requiring a unique geometric output for an arbitrary constructible graph would give a different test in positive characteristic. Take \(a\in k\setminus k^p\) in characteristic \(p>0\), \(X=\Spec k\) and \(Y=\Spec(k[y]/(y^p-a))\). There is a unique geometric output, yet \(Y(k)=\ee\) and \eqref{eq:res} fails at \(k\). Fractions avoid this issue. The criterion bounds the size of one successful rule per field, without bounding every possible map.
\end{remark}

\section{Reducing implication to fixed exceptional sets}\label{sec:reduce}

From now on \(k\) has characteristic zero.

\subsection{Which targets are allowed?}

A projective geometrically integral variety is \emph{geometrically \(1\)-bounded} if, over \(\kk\), the scheme of maps to it from every fixed smooth projective connected curve is of finite type. Define \(\CC_k\) to consist of finite disjunctions of the following alternatives. Choose a finite extension \(E_0/k\) and a product over \(E_0\) with factors of the following kinds.
\begin{enumerate}
\item An ordinary Severi--Brauer variety, that is, a form of projective space.
\item A geometrically \(1\)-bounded projective variety.
\item A torsor under an abelian variety with a finite reduced closed subscheme removed, possibly empty.
\item A nonempty open of a smooth projective geometrically integral curve of genus at least two.
\end{enumerate}
View this product as a \(k\)-scheme by composition with \(\Spec E_0\to\Spec k\). Thus \emph{one} embedding of \(E_0\) must serve all the factors (Example~\ref{ex:common}). An empty product gives \(\Spec E_0\), and an empty disjunction gives the false predicate. Tensor products of finite separable extensions split into fields, so \(\CC_k\) is stable under finite meets, joins and finite extension of the base.

\begin{theorem}\label{thm:class}
For \(P\in\LL\) and \(Q\in\CC_k\), the predicate \(\Rr(P,Q)\) is in \(\LL\). If \(Q\) has a proper presentation, \(\Rr(P,Q)\) has a smooth projective presentation.
\end{theorem}

\begin{lemma}[Source and constants]\label{lem:source}
To prove the finite-type assertion it suffices to use a smooth geometrically integral affine source over each finite extension of the base. The reduction does not increase source dimension. A zero-dimensional source works for every finite-type target.
\end{lemma}
\begin{proof}
Stratify the reduction of \(X\) into finitely many smooth integral affine pieces using generic smoothness over a perfect field and Noetherian induction. Implication takes a finite join in the source to a meet. For one piece \(U\) let \(E\) be the relative algebraic closure of \(k\) in \(k(U)\). This is finite over \(k\), and normality puts \(E\) in the coordinate ring of \(U\). Over \(E\) the piece is smooth and geometrically integral since its function field is regular over \(E\).

Write \(E\otimes_k K=\prod_j K_j\). Regard \(U\) as a scheme over \(k\) on the left and over \(E\) on the right. Writing a subscript on \(\Rr\) for the base field, we have
\[
 \Rr_k(P_U,Q)(K)=1
 \quad\Longleftrightarrow\quad
 \Rr_E(P_U,Q_E)(K_j)=1\quad\text{for every }j .
\]
Here \(Q_E\) is the restriction of \(Q\) to extensions of \(E\). Every \(U\)-point over a field extending \(K\) selects one factor, and every extension of any \(K_j\) is available for the test. If \(D/E\) presents the residual over \(E\), replace it by an affine representative using a finite disjoint union of affine opens. Then \(\Res_{E/k}D\) presents the conjunction since its \(K\)-points form \(\prod_j D(K_j)\). This Weil restriction is of finite type, as one sees by expanding the equations in a \(k\)-basis of \(E\).

For \(U=\Spec E\) the condition over \(E\) is simply \(Q_E\). This proves the last assertion, including nonreduced zero-dimensional sources after reduction. The empty source gives the true predicate.
\end{proof}

\begin{lemma}[Proper presentations]\label{lem:proper}
If \(Q\) has a proper presentation and \(R=\Rr(P,Q)\) belongs to \(\LL\), then \(R\) has a smooth projective presentation.
\end{lemma}
\begin{proof}
We have \(R(K)=R(K((t)))\). One direction is extension of scalars. For the other, suppose \(R(K((t)))=1\), take \(L/K\) with \(P(L)=1\), and use \(K((t))\subseteq L((t))\). Then \(Q(L((t)))=1\). Properness gives \(Q(L)=1\) by the valuative criterion.

Stratify a presentation of \(R\) as in Lemma~\ref{lem:source}. Compactify each smooth affine stratum \(S\) to a smooth projective integral \(W\) over its constants using resolution in characteristic zero \cite{Hir}. We claim \(P_W(K)=P_S(K((t)))\), viewing both over \(k\). Specialization proves one direction. For the other take a \(K\)-point of \(W\), which fixes an embedding of its constants. In positive dimension the completed local ring after base change is \(K[[z_1,\ldots,z_d]]\). Choose a nonzero element of the local ideal of the boundary, using \(1\) away from it. Such an element exists since the stratum is dense and the local ring is a domain. Its image in the completion is nonzero by injectivity. Its initial form is nonzero on some vector \(a\in K^d\) since \(K\) is infinite. The arc \(z_i=a_it\) has generic point in \(S\). In dimension zero \(S=W\). The disjoint union of these compactifications is smooth projective over \(k\) and presents \(R\).
\end{proof}

\subsection{The induction}

Let \(W/k\) be smooth, projective and geometrically integral. For a target predicate \(Q\) we seek a finite list of triples
\[
 (E,D,Z),\qquad E/k\text{ finite},\quad D/E\text{ of finite type},\quad
 Z\subsetneq W_E\text{ closed}.
\]
Say a triple is available over \(K\) if there is a \(k\)-embedding \(E\hookrightarrow K\) and a \(K\)-point of \(D\) for that embedding. We require two properties.
\begin{enumerate}
\item For each available triple and its chosen embedding, if \(L/K\) and \(x\in W(L)\setminus Z(L)\), then \(Q(L)=1\).
\item If \(Q(K(W))=1\), some triple is available over \(K\).
\end{enumerate}
Here \(K(W)\) denotes the function field of \(W_K\). The closed set \(Z\) must be fixed over \(E\), independently of the point of \(D\), so that induction applies to a fixed scheme.

\begin{prop}\label{prop:induct}
If each individual factor above admits such a list over every finite extension of \(k\) and for every \(W\), then Theorem~\ref{thm:class} holds.
\end{prop}
\begin{proof}
First form the list for an alternative over \(E_0\). Use \(W_{E_0}\), choose one triple per factor and take the tensor product of their fields over \(E_0\). For each field factor \(E\) take the product \(D\) of the resulting parameter schemes over \(E\) and the union \(Z\) of their closed subsets in \(W_E\). The union is proper by geometric integrality. An empty product gives \((E_0,\Spec E_0,\ee)\). Pool all lists for the disjunction.

Property \textup{(i)} follows by evaluating the factors with their compatible embeddings. For \textup{(ii)}, a positive generic test chooses an alternative. Its \(E_0\) embeds in \(K\) since \(K\) is algebraically closed in \(K(W)\). Apply \textup{(ii)} to the factors with this embedding. Their fields map simultaneously to \(K\), selecting a field factor of the tensor product. This proves both properties for \(Q\).

Now induct on source dimension over all finite extensions of the base at once. Lemma~\ref{lem:source} gives the initial case and reduces the step to a smooth geometrically integral affine \(U\) with smooth projective compactification \(W\). For each triple, the intersection \(U_E\cap Z\) has smaller dimension or is empty. Let \(R_Z/E\) present \(\Rr(P_{U_E\cap Z},Q_E)\) by induction. The required scheme is
\begin{equation}\label{eq:rec}
                  \coprod_{(E,D,Z)} D\times_E R_Z ,
\end{equation}
with each term viewed over the base. A \(K\)-point of \eqref{eq:rec} gives an embedding \(E\hookrightarrow K\) and points of both factors. For any \(L/K\), view \(x\in U(L)\) as a point of \(U_E\) for this embedding. Off \(Z\) apply \textup{(i)}, and on \(Z\) use \(R_Z\). Conversely, if the implication holds at \(K\), test at \(K(W)\) and apply \textup{(ii)}. For the selected embedding the original implication also holds on \(U_E\cap Z\), so \(R_Z(K)\ne\ee\). This gives a point of \eqref{eq:rec}. Lemma~\ref{lem:proper} proves the proper assertion.
\end{proof}

The test on \(U_E\cap Z\) uses the entire predicate \(Q_E\). It can choose a different alternative or a different embedding of the original field of constants. Example~\ref{ex:choice} shows why separate tests for the target components would lose this freedom.

\begin{example}[A common embedding is essential]\label{ex:common}
Let \(E=\Q(s)\) with \(s^2=2\) and \(K=\Q(\sqrt[4]{2})\subset\mathbb R\). Consider the two \(E\)-schemes given by \(x^2=s\) and \(y^2=-s\). Viewed separately over \(\Q\), each has a \(K\)-point, using opposite embeddings of \(E\). Their product over \(E\), viewed over \(\Q\), has none. A common embedding would give \(x^2+y^2=0\) with \(x\ne0\) in a real field.
\end{example}

\section{Splitting a Severi--Brauer variety}\label{sec:sb}

For a smooth projective geometrically integral \(W/k\), a \(K\)-point of its Picard scheme need not come from a line bundle over \(K\). This obstruction is the key to the first kind of factor. It lets us replace the degree reduction for maps to conics in \cite[Theorem~2.3]{Li} by a finite choice of Picard components for any \(W\).

\begin{lemma}[A uniform finite set of components]\label{lem:pic}
There is a finite Galois-stable union \(\mathcal P\) of geometric connected components of \(\Pic_{W/k}\), viewed over \(k\), such that for all \(K/k\) the obstruction map sends \(\mathcal P(K)\) onto
\[
                 \ker\bigl(\Br(K)\longrightarrow\Br(K(W))\bigr).
\]
\end{lemma}
\begin{proof}
Use the Picard--Brauer sequence and injectivity of the Brauer group of a regular integral scheme into that of its function field \cite[Chapters~3 and 5]{CTS}. They give exactness at the two middle terms of
\[
 \Pic(W_K)\longrightarrow\Pic_{W/k}(K)
 \xrightarrow{\partial_W}\Br(K)\longrightarrow\Br(K(W)).
\]
We must reduce the components while preserving the obstruction.

The N\'eron--Severi group \(M=\NS(W_{\kk})\) is finitely generated, including its torsion, and is unchanged on enlarging the algebraically closed field. This follows from the N\'eron--Severi theorem and the geometric connected components of the Picard scheme \cite{Kleiman,Poonen}. Choose a finite Galois extension \(L/k\) defining actual line bundles representing generators. Write \(G=\Gal(L/k)\). For each subgroup \(H\le G\), take representatives of the finite quotient \(M^H/|H|M^H\). Take all their \(G\)-translates and the corresponding Picard components. The resulting finite union is open and closed and descends to \(\mathcal P\) over \(k\).

Choose \(\kk\subseteq\overline K\) and let \(H\) be the image in \(G\) of the absolute Galois group of \(K\). Then \(L^H\subset K\) and the component of every rational Picard class lies in \(M^H\). For \(v\in M^H\), tensor products and duals of our bundles represent \(v\) over \(L\). The norm from \(L\) to \(L^H\) gives an actual line bundle of class \(\sum_{h\in H}hv=|H|v\), hence also a bundle over \(K\). If the given component is \(u+|H|v\) for a chosen representative \(u\), tensoring with the inverse of the norm bundle moves the class into \(\mathcal P(K)\). Its obstruction is unchanged by exactness. We retain the whole of each selected component.
\end{proof}

\begin{prop}\label{prop:sb}
If \(B/k\) is an ordinary Severi--Brauer variety, a single triple \((k,D,\ee)\) suffices for \(P_B\).
\end{prop}
\begin{proof}
The zero-dimensional case is immediate. Otherwise write \(\beta_K\) for the obstruction to the geometric hyperplane class of \(B_K\). This is the defining Brauer class up to sign, and its vanishing is equivalent to splitting \cite[Chapter~7]{CTS}. Thus \(B(K(W))\ne\ee\) exactly when \(-\beta_K\) occurs in Lemma~\ref{lem:pic}.

On \(V=W\times B\), the geometric Picard group is \(\Pic(W_{\kk})\oplus\Z\) by the projective bundle formula. Choose a very ample bundle \(A\) on \(W\) over \(k\). Consider the components on \(V\) indexed by
\[
              (v+n[A],1),\qquad v\text{ indexing a component of }\mathcal P .
\]
This finite list is Galois-stable. Choose \(n\) so large that all geometric line bundles on these components have nonzero sections. Indeed, over \(\kk\) one may rigidify at a point of \(W\) to obtain a Poincar\'e bundle on each selected component for \(W\). Relative Serre vanishing and generation on this finite-type family give a common twist. Taking external products with \(\mathcal O(1)\) on the projective-space factor preserves nonvanishing. The same choice works over every algebraically closed overfield.

Let \(D\) parametrize effective Cartier divisors on \(V\) with line bundle in these components. It is of finite type over \(k\). To see this, fix a polarization and use the divisor sequence. The Hilbert polynomial of a divisor is that of \(\mathcal O_V\) minus that of the inverse line bundle. These latter polynomials are constant on each geometric component by flatness of a Poincar\'e family. In the finitely many Hilbert schemes take the open locus of relative effective Cartier divisors and pull back the chosen components by the divisor-to-Picard map \cite[Theorem~3.7 and Definition~4.6]{Kleiman}. All conditions descend to \(k\).

Suppose \(B(K(W))\ne\ee\). Take a class of obstruction \(-\beta_K\) in \(\mathcal P(K)\), twist by \(A^n\), and take its external product with the hyperplane class on \(B_K\). Obstructions add by functoriality. Their cancellation gives an actual line bundle on \(V_K\). Since global sections commute with field extension, it has a nonzero section over \(K\). The scheme \(V_K\) is integral, so the section gives a Cartier divisor and hence \(D(K)\ne\ee\). Conversely, restricting the line bundle of any such divisor to the generic fiber over \(W_K\) gives an actual hyperplane bundle on \(B_{K(W)}\). Thus \(B\) splits there.

Finally, this splitting gives a rational map \(W_K\dashrightarrow B_K\). For every \(L/K\), smoothness of \(W_L\) and properness of \(B_L\) give \(W(L)\ne\ee\Rightarrow B(L)\ne\ee\) by Lang--Nishimura \cite[Theorem~3.6.11]{Poonen}. This verifies both properties.
\end{proof}

\section{Avoiding finitely many points on an abelian torsor}\label{sec:ab}

Let \(T\) be a torsor under an abelian variety \(A/k\), let \(B\subset T\) be finite and reduced, and put \(T^\circ=T\setminus B\). We use additive notation for the action, so \(z'-z\) is the unique group element taking \(z\) to \(z'\). For a torsor \(V\) write \(mV\) for its pushout by multiplication by \(m\), and \([m]_V:V\to mV\) for the natural map. These definitions require no choice of an origin on \(V\).

\subsection{Reducing the linear part}

Let \(\alpha:W\to V=\Alb^1_W\) be the universal map to the Albanese torsor, under \(J=\Alb^0_W\). Choose \(m\ge1\) annihilating its class \([V]\in H^1(k,J)\). For example the degree of any closed point of \(W\) works, by restriction and corestriction. Choose \(v_0\in(mV)(k)\) and put
\[
                        a_m=[m]_V\alpha-v_0:W\longrightarrow J.
\]

\begin{lemma}\label{lem:maps}
There is a finite list of finite extensions \(E/k\), nonzero homomorphisms \(\phi:J_E\to A_E\) and \(A_E\)-torsors \(D_\phi\) such that for every \(K/E\), \(D_\phi(K)\) is naturally in bijection with the maps \(W_K\to T_K\) with linear part \(\phi_K\). If a nonconstant rational map \(W_K\dashrightarrow T_K\) exists, then some listed \(E\) embeds in \(K\) with \(D_\phi(K)\ne\ee\).
\end{lemma}
\begin{proof}
A rational map to \(T_K\) extends on the smooth \(W_K\) by Weil's extension theorem, applied after splitting the torsor and then descending by uniqueness \cite[Theorem~3.1]{Milne}. The Albanese universal property \cite[Example~5.12.11]{Poonen} is compatible with field extension here \cite[Theorem~2.2]{ACV}. It identifies a map with an equivariant map \(V_K\to T_K\) of linear part \(\psi\in\Hom_K(J,A)\). It is constant exactly when \(\psi=0\). For a fixed \(\phi\), take
\[
                 D_\phi=\operatorname{Isom}_{A_E}(\phi_* V_E,T_E),
\]
the torsor of equivariant isomorphisms from the pushout to the target. After a splitting extension these isomorphisms are translations. Descent gives the \(A_E\)-torsor of class \([T_E]-\phi_*[V_E]\). Composing the universal isomorphism with the pushout map and \(\alpha_E\) gives the evaluation \(D_\phi\times_E W_E\to T_E\) and the asserted bijection on field points.

The group \(M=\Hom_{\kk}(J,A)\) is free of finite rank and unchanged by algebraically closed extension \cite[Theorem~12.5 and Corollary~20.4(b)]{Milne}. Indeed a homomorphism over an arbitrary algebraically closed overfield descends to a finitely generated extension of \(\kk\), which is regular. This is the case to which the cited corollary applies. Take \(L/k\) finite Galois defining all generators. For each \(H\le\Gal(L/k)\) with \(M^H\ne0\), take representatives of \(M^H/mM^H\) over \(E=L^H\), using a nonzero multiple of \(m\) in the zero coset. All representatives are nonzero.

For a nonconstant map over \(K\), take \(H\) as in Lemma~\ref{lem:pic}. Then \(M^H=\Hom_K(J,A)\) and \(E\subseteq K\). Write \(\psi-\phi=m\eta\) for the appropriate representative. Subtracting the map \(\eta a_m\) from the given map changes its linear part to \(\phi\) and gives a \(K\)-point of \(D_\phi\).
\end{proof}

\subsection{Two evaluations and a fixed exceptional set}

Reduction modulo \(m\) controls the linear part as in the genus-one argument of \cite[Theorem~2.3]{Li}. It gives no control over the points sent to \(B\). We now show that two evaluations handle all but finitely many translation parameters.

\begin{prop}\label{prop:two}
For each family in Lemma~\ref{lem:maps} there is a finite reduced \(F_\phi\subset D_\phi\) with
\[
       \# F_\phi(\overline E)\le m^{2\dim A}\bigl(\#B(\overline E)\bigr)^2 .
\]
For any \(f\in (D_\phi\setminus F_\phi)(K)\) and any \(x\in W(L)\), \(L/K/E\), at least one of
\[
                          f(x),\qquad f(x)+\phi(a_m(x))
\]
lies in \(T^\circ(L)\). In particular \(P_{T^\circ}\) admits a finite list as in Section~\ref{sec:reduce}.
\end{prop}
\begin{proof}
Over \(D_\phi\), push the universal equivariant map from \(V_E\) to \(T_E\) out by multiplication by \(m\). This gives a family of maps from \(mV_E\) to \(mT_E\) with linear part \(\phi\). Evaluation at \(v_0\) gives a morphism \(\theta:D_\phi\to mT_E\) satisfying
\begin{equation}\label{eq:theta}
               [m]_T(f(x))=\theta(f)+\phi(a_m(x)).
\end{equation}
Translating \(f\) by \(a\) translates \(\theta(f)\) by \(ma\), so geometrically \(\theta\) is multiplication by \(m\) followed by a translation. It is finite of degree \(m^{2\dim A}\).

If both displayed values belong to the boundary, call them \(z,z'\) in that order. Equation~\eqref{eq:theta} gives
\[
                        \theta(f)=[m]_T z-(z'-z).
\]
Take the reduced inverse image under \(\theta\) of this finite Galois-stable set of values as \(z,z'\) vary over \(B(\overline E)\). It gives \(F_\phi\) and the stated bound. The construction survives all further extensions. It only bounds the exceptional set. A parameter in \(F_\phi\) need not actually give two boundary values at any one point.

Include the constant triple \((k,T^\circ,\ee)\) and the triples \((E,D_\phi\setminus F_\phi,\ee)\). For each closed parameter \(f\in F_\phi\) with residue field \(E'\), also include
\[
                        (E',\Spec E',f^{-1}(B_{E'})).
\]
The last closed set is proper since the linear part is nonzero. Off it one evaluates \(f\). A point over \(K(W)\) gives either a constant point of \(T^\circ(K)\) by regularity, or a nonconstant map to \(T_K\). Apply Lemma~\ref{lem:maps} in the latter case. The resulting parameter either avoids \(F_\phi\) or factors through one of its residue fields. This proves both requirements, including when the original map and its replacement meet the boundary at different points.
\end{proof}

\section{Bounded targets and open curves}

\begin{lemma}\label{lem:bounded}
For a geometrically \(1\)-bounded projective target \(T\), the scheme \(\HH_k(W,T)\) is of finite type and every rational map \(W_K\dashrightarrow T_K\) extends to a morphism. Thus \((k,\HH_k(W,T),\ee)\) is a suitable triple.
\end{lemma}
\begin{proof}
By Javanpeykar and Kamenova \cite[Theorem~9.3]{JK}, the Hom scheme for \(W_{\kk}\) and \(T_{\kk}\) is of finite type. Formation of the Hom scheme commutes with field extension, so finite type descends to \(k\). This only uses the result for a fixed source. The correction \cite{JKcorr} concerns a separate uniformity assertion for varying sources.

There is no geometric rational curve in \(T\) over any algebraically closed extension. Otherwise precomposing a nonconstant map from \(\PP^1\) with maps of increasing degree contradicts finite type of the Hom scheme for \(\PP^1\), since degree in a polarization is locally constant. Resolve the indeterminacies of the rational map by smooth blowups in characteristic zero \cite{Hir}. On each geometric fiber of the last blowup the resolved morphism is constant, since the fiber is a point or a projective space and any two of its points lie on a line in the latter case. The reduced image of its graph in the product of the preceding variety with \(T_K\) is proper and quasi-finite over the preceding variety. It is finite birational, hence isomorphic to that normal variety. Descend one blowup at a time. Evaluation now gives the first property of the list, and extension gives the second.
\end{proof}

\begin{prop}\label{prop:curve}
Let \(C/k\) be a smooth projective geometrically integral curve of genus \(g\ge2\) and \(C^\circ=C\setminus B\) a nonempty open. Then \(P_{C^\circ}\) admits a finite list of triples.
\end{prop}
\begin{proof}
The curve \(C\) is geometrically \(1\)-bounded. For a fixed smooth projective connected source curve \(H\), Riemann--Hurwitz bounds the degree of a nonconstant map by \((2g(H)-2)/(2g-2)\). The graphs, including those of constant maps, have finitely many Hilbert polynomials in a product polarization. Their Hom scheme is therefore of finite type. Apply Lemma~\ref{lem:bounded} to \(C\).

We show that the nonconstant maps \(W_{\kk}\to C_{\kk}\) form a finite set. At any such \(f\), the tangent space is \(H^0(W_{\kk},f^*T_C)\). If \(W\) is a curve the line bundle has negative degree. In higher dimension a nonzero section would remain nonzero on a general smooth complete-intersection curve. The restriction of \(f\) to this curve is nonconstant, since the pullback of a point of \(C\) is a nonzero effective divisor and has positive intersection with a high power of a very ample class. The same negative degree gives a contradiction. The zero-dimensional case has no nonconstant maps.

In positive dimension the nonconstant locus is open and closed, as the degree of the pullback of an ample bundle against a fixed complete-intersection curve is locally constant and is positive precisely there. It is a finite-type scheme whose geometric closed points have zero tangent space, hence is finite \'etale. This also accounts for maps over arbitrary extension fields. Use \((k,C^\circ,\ee)\) for constants. For each closed point of the nonconstant locus, with field \(E\) and map \(f\), use \((E,\Spec E,f^{-1}B)\). The inverse image is proper since \(f\) dominates \(C_E\). These triples work by extension to \(C\) and evaluation off the inverse image.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:class} and \ref{thm:main}]
Propositions~\ref{prop:sb}, \ref{prop:two} and \ref{prop:curve} and Lemma~\ref{lem:bounded} supply all the lists required by Proposition~\ref{prop:induct}. This proves Theorem~\ref{thm:class}.

For a scheme of dimension at most one stratify its reduction into smooth integral pieces and pass to their constants as in Lemma~\ref{lem:source}. Zero-dimensional pieces give finite extensions. Each curve piece is open in its smooth projective geometrically integral completion over the constants. In genus zero this is a conic. Over any extension with a point it is a projective line, whose rational points are dense over an infinite field. Thus the open has the same spectrum as the conic. In genus one the smooth projective completion is a torsor under its Jacobian, and the stratum is obtained by deleting finitely many closed points. Higher genus is covered by Proposition~\ref{prop:curve}. This places the whole spectrum in \(\CC_k\). Proposition~\ref{prop:top} identifies the greatest solution.
\end{proof}

\section{The first failure of finite implication}\label{sec:boundary}

For a nonzero spectrum \(P\) let \(d(P)\) be the minimum dimension of a finite-type presentation. Set \(d(0)=-\infty\). For nonzero \(P\) this is the essential dimension of the corresponding detection functor, by the zero-variable case of \cite[Corollary~6.23]{DDF}. One can replace a scheme by its reduced affine charts without increasing dimension. For instance, every scheme with a \(k\)-point has spectrum \(1\) and hence minimum dimension zero.

\begin{cor}\label{cor:sharp}
In characteristic zero, failure of \(\Rr(P,Q)\) to have a finite-type presentation requires
\[
                               d(P)\ge1,\qquad d(Q)\ge2 .
\]
Over \(\Q\) both equalities occur together, even for spectra presented by smooth projective geometrically integral varieties.
\end{cor}
\begin{proof}
Lemma~\ref{lem:source} and Theorem~\ref{thm:main} give the lower bounds. For the matching upper bounds take the genus-one curve \(C\) and surface \(Y\) over \(\Q\) in \cite[Theorem~1.1]{Li}. For each \(K/\Q\),
\[
                \Rr(P_C,P_Y)(K)=1\quad\Longleftrightarrow\quad Y(K(C))\ne\ee .
\]
The forward implication uses the generic point. Conversely a rational map to the proper \(Y_K\) suffices by Lang--Nishimura after every extension. The construction in \cite[Theorem~1.2 and \S6.1]{Li} supplies formally real number fields \(F_i\) for which the test holds and the least degree of an intermediate field \(\Q\subsetneq M\subseteq F_i\) tends to infinity. Thus a nonprincipal ultraproduct \(F_*\) is formally real and contains no algebraic elements over \(\Q\) outside \(\Q\). Indeed each irreducible rational polynomial of degree greater than one eventually has no root in \(F_i\). For this pair a map over a formally real field forces a point with algebraic coordinates on a fixed curve \(S\) having no \(\Q\)-point \cite[Lemmas~3.1--3.2]{Li}. Such a point is impossible over \(F_*\). By Proposition~\ref{prop:cert} the implication cannot have a finite-type presentation. The dimensions of those two presentations are therefore minimal.
\end{proof}

\begin{remark}
This is a threshold for the \emph{possibility} of failure. For example, a product of any number of conics has finite implication from every source by Theorem~\ref{thm:class}.
\end{remark}

\section{A finite criterion for relative difference}\label{sec:diff}

For finite-type \(X,Y\) we seek the least \(D\in\LL\) with \(P_X\le P_Y\vee D\). Call any \(D\) satisfying this inequality a \emph{cover} of the pair, whether or not it is least. All comparisons are in the full finite-type lattice, even if \(X\) and \(Y\) are proper.

If \(X\) has dimension zero, write \(X_{\rm red}=\coprod_i\Spec E_i\). Over any characteristic-zero field,
\begin{equation}\label{eq:zero}
                  P_X\dif P_Y=\bigvee_{i:Y(E_i)=\ee}P_{\Spec E_i}.
\end{equation}
Indeed a cover must hold on each retained \(E_i\) and hence on all its extensions. The omitted fields already give points of \(Y\). The issue in positive dimension is the gap between a point over a function field and points over its finite specializations.

\subsection{Specialization with control of intermediate fields}

Symmetric specialization over \(T\) controls intermediate fields containing \(T\) \cite[Theorem~1.1]{Kadets}. We also need control of proper subfields that do not contain \(T\).

\begin{lemma}\label{lem:blocks}
Let \(k\) be a number field, \(T/k\) finite, and \(S/T\) a smooth geometrically integral quasi-projective variety of positive dimension. There are finite extensions \(N/T\) of arbitrarily large degree with \(S(N)\ne\ee\) such that
\begin{equation}\label{eq:sub}
                   k\subseteq M\subsetneq N \quad\Longrightarrow\quad M\subseteq T.
\end{equation}
\end{lemma}
\begin{proof}
\hd{A cover with symmetric monodromy}
By Bertini over the infinite field \(T\), successive general hyperplane sections in a projective embedding give a smooth geometrically integral curve in \(S\), using \(S\) itself in dimension one. Let \(H\) be its smooth projective completion. Take an arbitrarily high power of a very ample bundle on \(H\), of degree \(r>2g(H)+2\), with \(r\ge3\). Two general sections give a morphism \(h:H\to\PP^1_T\) of degree \(r\) with simple ramification and distinct branch values.

For detail, the bundle separates all subschemes of length at most four by Riemann--Roch. For a fixed geometric point, a common zero imposes two conditions on the pair of sections. Outside the common-zero locus, after choosing an affine target coordinate, the ratio has arbitrary jets through order two. Ramification index at least three therefore imposes two conditions. At two distinct fixed points the two first jets are independent, so ramification at both with the same value imposes three conditions. The points vary in dimensions one, one and two respectively. Avoiding these proper loci is possible over \(T\). Geometric integrality gives transitive geometric monodromy. Each branch inertia group is generated by a transposition. These groups and their conjugates generate the geometric monodromy, since the quotient by the subgroup they generate would give an everywhere unramified cover of the geometric projective line and must be trivial. It is \(S_r\), as the graph of these transpositions is connected.

\hd{Separating the conjugate covers}
Arrange that infinity is unbranched. Put \(e=[T:k]\). Translate the target by \(a\in T\) so that the branch sets for the \(e\) embeddings \(T\hookrightarrow\kk\) are pairwise disjoint. Indeed for each pair \(\sigma\ne\tau\) only finitely many differences \(\sigma(a)-\tau(a)\) are excluded. Multiples over \(k\) of a primitive element suffice. Over \(\kk(t)\) the conjugate Galois closures are jointly linearly disjoint. The intersection of any one with the compositum of the others is everywhere unramified by the disjoint branch sets, hence trivial.

View the translated cover as a cover of \(\PP^1_k\) by composition with \(\PP^1_T\to\PP^1_k\). Its arithmetic monodromy group \(G\) acts transitively on the \(er\) sheets and preserves the system of \(e\) blocks indexed by the embeddings of \(T\). It contains the geometric group \(S_r^e\) acting independently within the blocks.

\hd{Specializing the entire tower}
Remove the branch values and the images of the finitely many points missing from the open curve. Over the remaining open of \(\PP^1_k\), the Galois closure is a connected finite \'etale \(G\)-torsor. Its total space is integral as a \(k\)-scheme, even though the constants may be larger than \(k\). Hilbert irreducibility \cite[Chapter~3]{Serre} gives a \(k\)-value with connected fiber. Explicitly one can use the irreducible polynomial over \(k(t)\) of a primitive element, shrinking so that the polynomial presents the finite algebra. Irreducibility at specialization suffices, without geometric irreducibility.

The connected fiber has full Galois group \(G\), since a subgroup acting transitively on the regular \(G\)-set has to be \(G\). If \(H_1\le H_2\le G\) stabilize one sheet and its block, specialization therefore retains the map of \(G\)-sets
\[
                              G/H_1\longrightarrow G/H_2 .
\]
The source corresponds to a field \(N\) of degree \(er\) over \(k\), the target to \(T\). The fibers are precisely the blocks of embeddings of \(N\) with a given restriction to \(T\). This yields \(S(N)\ne\ee\) and \([N:T]=r\).

\hd{Subfields}
For \(k\subseteq M\subsetneq N\), equality on \(M\) gives a \(G\)-invariant equivalence relation on the embeddings of \(N\). Since \(N/M\) is separable of degree greater than one, two distinct sheets agree on \(M\). If they are in different blocks, move one within its block while fixing the other. Transitivity of the equivalence relation then gives two distinct equivalent sheets in the same block. The symmetric action within that block and transitivity on blocks now force all sheets in each block to agree on \(M\). In particular all \(T\)-embeddings of \(N\) agree on \(M\), proving \(M\subseteq T\).
\end{proof}

\subsection{A test at a single finite extension}

For the next observation it suffices that there is a finite-type \(Z/k\) such that
\begin{equation}\label{eq:thin}
         P_Z\le P_X\le P_Y\vee P_Z,\qquad
         Z(N)\ \text{is finite for every finite }N/k .
\end{equation}
If \(X\) has this finiteness property, take \(Z=X\). The weaker condition also applies, for example, to \(X=Z\times\mathbb A^1_k\) with \(Z\) as above. For each finite \(N/k\) we have
\begin{equation}\label{eq:forced}
 \begin{aligned}
 &D(N)=1\text{ for every cover }D \\
 &\qquad\Longleftrightarrow\
   \exists\, M,\quad k\subseteq M\subseteq N,\quad X(M)\ne\ee,\quad Y(M)=\ee .
 \end{aligned}
\end{equation}
Indeed such a field \(M\) forces every cover to hold over \(M\) and hence over \(N\). Conversely, if there is no such field, let \(A\) consist of the images in \(Z\) of all its \(N\)-points. These are finitely many closed points. Each \(z\in A\) has \(\kappa(z)\) embedded in \(N\), and \(Z(\kappa(z))\ne\ee\) implies \(X(\kappa(z))\ne\ee\). Hence \(Y(\kappa(z))\ne\ee\). Over any field, a \(Z\)-point with image in \(A\) therefore gives a \(Y\)-point. By \eqref{eq:thin}, \(P_{Z\setminus A}\) is still a cover and is false over \(N\). This proves \eqref{eq:forced}.

\subsection{The criterion}

Let \(X,Y\) be of finite type over a number field \(k\). Choose a partition of \(X_{\rm red}\) into finitely many locally closed pieces of two kinds. Pieces of the first kind admit a morphism to \(Y\). The remaining pieces \(U_i\) are smooth integral quasi-projective strata satisfying
\begin{equation}\label{eq:generic}
                           Y(k(U_i))=\ee .
\end{equation}
Such a partition exists. On each irreducible component test its generic point, shrink to a smooth affine open disjoint from the other components, and extend a generic map wherever one exists after a further shrinking. Repeat on the closed complement. Also partition \(Y_{\rm red}\) into smooth integral affine strata \(V_j\). Write \(K_i,L_j\) for the relative algebraic closures of \(k\) in \(k(U_i),k(V_j)\), respectively. As in Lemma~\ref{lem:source}, each stratum is geometrically integral over its own constants. For a nonaffine stratum the constants act on every normal affine open and these actions agree on overlaps.

\begin{theorem}[Intermediate fields]\label{thm:criterion}
Suppose \(X(E)\) is finite for every finite extension \(E/k\), or more generally that \eqref{eq:thin} holds. The relative difference \(P_X\dif P_Y\) exists if and only if for every \(i,j\) and every field factor \(T\) of \(K_i\otimes_k L_j\) there is a field \(M\) satisfying
\begin{equation}\label{eq:criterion}
             k\subseteq M\subseteq T,\qquad X(M)\ne\ee,\qquad Y(M)=\ee .
\end{equation}
When it exists,
\[
                             P_X\dif P_Y=\bigvee_i P_{U_i}.
\]
The condition is vacuous for an empty list of factors, and an empty join is zero.
\end{theorem}
\begin{proof}
\hd{Sufficiency}
The displayed join is a cover since the other strata map to \(Y\). Let \(D\) be any cover and let \(U_i(F)\ne\ee\). If \(Y(F)=\ee\), then \(D(F)=1\). Otherwise a point of \(Y(F)\) lies on some \(V_j\). The two points give \(K_i\otimes_k L_j\to F\), selecting an embedding of a field factor \(T\). By \eqref{eq:criterion}, \(D(M)=1\) for a subfield of \(T\). Hence \(D(F)=1\) in this case as well. This proves leastness and uses no point-finiteness assumption.

\hd{Necessity}
Suppose a least cover \(P_D\) exists and \eqref{eq:criterion} fails for a factor \(T\). The stratum \(U_i\) has positive dimension, since otherwise \(U_i=\Spec K_i\) and \(M=K_i\) would work by \eqref{eq:generic}. The cover must hold at \(k(U_i)\), so there is a nonempty affine open \(O\subseteq U_i\) with a morphism \(O\to D\). Use the two embeddings specified by \(T\) to form
\[
                   S=(O\times_{K_i}T)\times_T(V_j\times_{L_j}T).
\]
Taking these base changes over the respective constant fields makes \(S\) smooth, geometrically integral and of positive dimension over \(T\). Lemma~\ref{lem:blocks} gives \(N\) with \eqref{eq:sub}. In particular \(D(N)\) and \(Y(N)\) are nonempty.

Since \(P_D\) is least and \(D(N)\ne\ee\), \emph{every} cover holds over \(N\). By \eqref{eq:forced} there is a subfield \(M\) of \(N\) with \(X(M)\ne\ee\) and \(Y(M)=\ee\). It must be proper in \(N\), since \(Y(N)\ne\ee\). Hence \(M\subseteq T\), contradicting failure of \eqref{eq:criterion}.
\end{proof}

For a given partition only finitely many fields occur, since a finite separable extension has only finitely many intermediate fields. The formula is independent of the partition by uniqueness of the least cover. In particular it suffices that the \(U_i\) have finitely many points over every finite extension, by taking \(Z=\coprod_i U_i\) in \eqref{eq:thin}. The other strata may have infinitely many points. Example~\ref{ex:conic} shows that necessity can fail without a finiteness hypothesis.

\begin{cor}[A single stratum]\label{cor:single}
Let \(X\) be smooth, integral and quasi-projective over a number field, with \(X(E)\) finite for every finite \(E/k\). Suppose \(Y(k(X))=\ee\). Then \(P_X\dif P_Y\) exists exactly when \(Y(E)=\ee\) for every finite extension \(E/k\) minimal for \(X\) in the sense of Theorem~\ref{thm:curvediff}. When it exists it equals \(P_X\).
\end{cor}
\begin{proof}
Use \(X\) as the only stratum \(U_i\). If the difference exists it is \(P_X\) by Theorem~\ref{thm:criterion}. For a minimal \(E\), every cover must then hold over \(E\). The field \(M\) in \eqref{eq:forced} must be \(E\), giving \(Y(E)=\ee\).

Conversely assume all minimal fields fail the target test. If \(\dim X=0\), use \eqref{eq:zero}. Otherwise, for any factor \(T\) in Theorem~\ref{thm:criterion}, let \(K_0\) be the constants of \(X\) and apply Lemma~\ref{lem:blocks} to
\[
                  (X\times_{K_0}T)\times_T(V_j\times_{L_j}T).
\]
This gives \(N/T\) with both an \(X\)-point and a \(Y\)-point. Choose \(k\subseteq M\subseteq N\) minimal with \(X(M)\ne\ee\). Then \(Y(M)=\ee\), so \(M\subsetneq N\) and hence \(M\subseteq T\). This verifies \eqref{eq:criterion}.
\end{proof}

\section{Curves and the sharp asymmetry}\label{sec:examples}

\begin{proof}[Proof of Theorem~\ref{thm:curvediff}]
Write \(Q=P_Y\). If \(Q(k(C))=1\), a rational map to \(Y\) is defined on a nonempty open. Only finitely many closed points outside it can have \(Q(\kappa(x))=0\). Each such field forces every cover to hold there. Their join is a cover because every field-valued point of \(C\) either maps to the generic point or has closed image. This proves (i).

Suppose \(Q(k(C))=0\). Faltings's theorem \cite{Faltings} makes \(C(E)\) finite for every finite \(E/k\). Corollary~\ref{cor:single} gives (ii). When \(C(k)=\ee\), apply Lemma~\ref{lem:blocks} with \(T=k\) and \(S=C\). The resulting fields of unbounded degree have no proper intermediate field other than \(k\) and are therefore minimal for \(C\).
\end{proof}

\begin{cor}\label{cor:geoint}
Let \(C\) be as in Theorem~\ref{thm:curvediff} with \(C(k)=\ee\).
\begin{enumerate}
\item For every nonempty geometrically integral proper \(Y/k\), \(P_C\dif P_Y\) exists exactly when \(Y(k(C))\ne\ee\), and then it is zero.
\item For every finite extension \(E/k\) of prime degree, \(P_C\dif P_{\Spec E}\) does not exist.
\end{enumerate}
\end{cor}
\begin{proof}
In (i), a \(k(C)\)-point of \(Y\) gives a rational map that extends on the smooth curve by properness. Otherwise take a dense smooth affine open of \(Y\) with constants \(k\). Condition~\eqref{eq:criterion} fails for \(T=k\). In (ii), regularity excludes an embedding of \(E\) into \(k(C)\). For \(T=E\) the only choices are \(M=k\), which lacks a \(C\)-point, and \(M=E\), which has a point of \(\Spec E\).
\end{proof}

\begin{prop}[Restricting the allowed covers]\label{prop:properdiff}
Over any characteristic-zero base, in the sublattice of spectra with proper presentations every relative difference exists. Write \(P=\bigvee_a P_{W_a}\) using smooth projective integral \(W_a\). For a proper spectrum \(Q\) the least \emph{proper} cover is
\[
                            \bigvee_{a: Q(k(W_a))=0}P_{W_a}.
\]
\end{prop}
\begin{proof}
Apply Lemma~\ref{lem:proper} to \(\Rr(1,P)=P\) to get such a decomposition. For every proper spectrum \(D\), the condition \(D(k(W_a))=1\) implies \(P_{W_a}\le D\) by Lang--Nishimura over the constants of \(W_a\). Indeed the generic point gives a rational map and every field-valued point selects an embedding of those constants. Apply this first to \(Q\) for the omitted indices, then to any proper cover for the retained indices.
\end{proof}

\begin{example}[One source, three targets]\label{ex:curves}
Over \(\Q\) take the smooth projective models
\[
                 C:\ y^2=-(x^6+1),\qquad H:\ y^2=-(x^8+1).
\]
The polynomials have simple roots. Their double covers of the projective line are branched at six and eight finite points, respectively, so the genera are two and three. Neither model has a real point. On the affine chart the right side is negative, and at infinity the equation in \(y/x^{g+1}\) gives a square equal to \(-1\).
\begin{enumerate}
\item For \(E=\Q(i)\), Corollary~\ref{cor:geoint}(ii) gives failure of \(P_C\dif P_{\Spec E}\). Formula~\eqref{eq:zero} makes the pair of dimensions \((1,0)\) minimal among nonempty presentations.
\item A map \(C\to H\) over \(\Q\) cannot be constant, and a nonconstant map would require \(2\ge4\deg f\) by Riemann--Hurwitz. Thus \(P_C\dif P_H\) fails by Corollary~\ref{cor:geoint}(i).
\item For the conic \(B:u^2+v^2+3w^2=0\), \(C\) has a \(\Q_3\)-point by setting \(x=1\) and lifting \(y=1\bmod 3\) in \(y^2=-2\). The conic has none. A primitive integral triple would have \(3\mid u\) and \(3\mid v\) by reduction modulo \(3\). Reduction modulo \(9\) would then force \(3\mid w\). A rational map \(C\dashrightarrow B\) would extend and give such a point. Again \(P_C\dif P_B\) fails.
\end{enumerate}
For all three targets the implication has a finite-type presentation by Theorem~\ref{thm:main}. The least proper cover is \(P_C\) by Proposition~\ref{prop:properdiff}. Allowing covers given by open subschemes as in Theorem~\ref{thm:criterion} destroys leastness in the full lattice.
\end{example}

\hd{A second proof for the quadratic field}
We can verify Example~\ref{ex:curves}(i) without Lemma~\ref{lem:blocks}. Any putative least cover \(P_D\) gives a morphism \(O\to D\) on a nonempty open \(O\subset C\), since \(E\) does not embed in \(\Q(C)\). Over \(E\), put \(t=y+ix^3\). On the affine curve we have
\[
              (y+ix^3)(y-ix^3)=-1,\qquad
              x^3=\frac{t+t^{-1}}{2i},\qquad
              y=\frac{t-t^{-1}}{2}.
\]
Choose \(t\in E^\times\) avoiding the finitely many values from the affine complement of \(O_E\). The cubic equation for \(x\) has a root in some extension \(N/E\) of odd degree, by taking an irreducible factor of odd degree. Hence \(O(N)\ne\ee\) and every cover would hold over \(N\). By \eqref{eq:forced}, using Faltings's theorem, some \(\Q\subseteq M\subseteq N\) would have \(C(M)\ne\ee\) but \(i\notin M\). Since \(C\) has no real point, \(M\) has no real embedding and \([M:\Q]\) is even. Yet \(i\notin M\) implies \([ME:E]=[M:\Q]\), which divides the odd number \([N:E]\). This is impossible.

\begin{example}[Why a finiteness hypothesis matters]\label{ex:conic}
Keep \(E=\Q(i)\) and use the conic \(B\) of Example~\ref{ex:curves} as the source. It has no rational point and has the \(E\)-point \([1:i:0]\). As before \(E\) does not embed in \(\Q(B)\), and the intermediate-field condition fails for \(T=E\). Nevertheless
\[
                           P_B\dif P_{\Spec E}=P_B.
\]
Indeed every cover holds over \(\Q(B)\), so a nonempty open of \(B\) maps to a presentation of the cover. Over any field \(F/\Q\) with \(B(F)\ne\ee\), \(B_F\) is a projective line and the open has an \(F\)-point. This forces every cover to contain \(P_B\). Every cover therefore holds at \(E\), yet neither \(\Q\) nor \(E\) satisfies the right side of \eqref{eq:forced} for \(N=E\). Here \(B(E)\) is infinite, and \eqref{eq:forced} rules out even an auxiliary \(Z\) as in \eqref{eq:thin}.
\end{example}

\Needspace{9\baselineskip}
\begin{example}[Why the target cannot be treated one alternative at a time]\label{ex:choice}
Keep \(C\) and \(E=\Q(i)\) from Example~\ref{ex:curves}. The point \((0,i)\) belongs to \(C(E)\). Let \(A\) be the finite set of images of all points of \(C(E)\), and put \(U=C\setminus A\). Every point in \(A\) has residue field isomorphic to \(E\), as \(C(\Q)=\ee\). Consequently
\[
            P_C=P_U\vee P_{\Spec E},\qquad P_C\dif P_U=P_{\Spec E}.
\]
The second identity follows from Theorem~\ref{thm:curvediff}(i), since \(U(E)=\ee\). The implication from \(C\) to the disjunction holds at \(\Q\). Neither separate implication holds there. The extension \(E\) rules out \(U\), and \(\Q(C)\) rules out \(\Spec E\). This is precisely the choice retained by the recursion in \eqref{eq:rec}.
\end{example}

\Needspace{13\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}